%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\input{metadata}
\input{preamble}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}
\newcommand{\prooflink}[2]{%
  \par\nobreak\vspace{4bp}
  \noindent{\fontsize{12bp}{16bp}\selectfont\sffamily
    \hyperlink{proof:#1}{#2 on
  page~\pageref*{proof:#1}}}%
}
\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newcommand{\prooflink}[2]{\par\hyperlink{proof-#1}{#2}\par}
\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  \input{abstract}
\end{abstract}

\input{manuscript}
\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}

%% file: metadata.tex
\newcommand{\PaperTitle}{Painting linear hypergraphs at the shattering threshold}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

%% file: preamble.tex
\usepackage{amsmath,amssymb}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

%% file: abstract.tex
How many chances does each vertex need to receive a color if
the next offer can depend on every previous decision?
For fixed $s\ge2$ we prove that
$(1+O_s(\log\log\Delta/\log\Delta))(s\Delta/\log\Delta)^{1/s}$
tokens suffice for batched correspondence painting of every
linear $(s+1)$-uniform hypergraph of maximum degree $\Delta$.
This implies the coloring conjecture of Dhawan, Methuku and Vo.
In particular, a Steiner triple system on $n$ points requires
at most $(1+o(1))\sqrt{n/\log n}$ tokens per point.
We keep track of the chance that one decision destroys two
future choices together. This allows short cycles without
partitioning the vertices.

For fixed correspondence covers we bound the probability
that random sublists admit no coloring, with a matching order
of the exponent for some covers. For fractional coloring we
obtain the same leading upper bound with degeneracy in place
of maximum degree, and simultaneous guarantees in terms of
each vertex's own degree.

%% file: manuscript.tex
\section{How many chances does a vertex need?}

Think of three points on a line. If two accept red now, the
third must pass up red. But that third point may be down to
its last offer. How can we decide which points to paint
without knowing what colors will come next?

We study this question in the game of Peng and Wu~\cite{pw}.
The answer already has consequences for ordinary coloring
when all colors are known in advance.

\input{sections/claim}

\subsection{Which dependencies matter?}

Each choice that survives a threat gets more weight. This
preserves its mean. Two choices that survive together can
gain too much weight in product. We measure that gain at the
step that creates it. The same calculation lets us handle
two different problems.

For painting, we use a local lemma to choose outcomes and
protect the next turn. For fractional coloring we actually
sample the decisions. We can then afford to give up on a
vertex occasionally, provided the chance of doing so is small
at that vertex's own degree. These results build on the
coloring and sampling questions of~\cite{dmv,yz}
and the ordered independent-set processes of~\cite{dlmvy,ordered}.

\input{sections/proof}

\section*{AI use declaration}
The author directed the research. OpenAI coding agents
developed the arguments and drafted the paper. Separate
AI readers examined earlier versions of the proofs.
The results have not been formally verified or externally
peer reviewed.

%% file: sections/claim.tex
\subsection{The rules}\label{the-rules}

A finite hypergraph is linear if two distinct edges have at most one vertex in common. We use natural logarithms. In the batched correspondence game each vertex starts blank with \(q\) tokens of its own. In a turn the proposer spends any positive number of remaining tokens, distributed arbitrarily over blank vertices. At each such vertex the tokens are distinct local choices. On each edge the proposer can forbid any tuples of current choices forming a matching, so two forbidden tuples there differ at \textbf{every} coordinate. After seeing the whole turn the painter can take at most one current choice at each vertex. This paints the vertex permanently. No forbidden tuple may be taken. Constraints apply only within the current turn. All current choices expire. The painter must paint each vertex before or on exhaustion of its tokens, against any adaptive proposer.

This includes ordinary painting, with a single fresh color offered once each to a set of blank vertices. A single turn offering everything gives correspondence coloring, also called DP-coloring. For lists, forbid constant tuples.

\begin{statementblock}{Theorem}{paint}{Adaptive painting and fixed covers}

Fix an integer \(s\ge2\). Suppose every edge of a linear hypergraph has size between \(3\) and \(s+1\). For all sufficiently large integers \(q\) the painter wins if at every vertex \(i\)

\[ \sum_{e\ni i} q^{1-|e|}
       \le \log q-C_s\log\log q,\quad C_s=200(s+1).             \tag{1}\]

In the single-turn game it suffices to impose (1) separately at each local choice, counting only edges with a forbidden tuple using that choice. There is no bound on the number of vertices.

\prooflink{paint}{Completion}\end{statementblock}

For uniformity \(s+1\) and maximum degree \(\Delta\) the left side is at most \(\Delta/q^s\). Take

\[ q=\left\lceil
 \left(1+K_s\frac{\log\log\Delta}{\log\Delta}\right)
 \left(\frac{s\Delta}{\log\Delta}\right)^{1/s}
 \right\rceil.\]

Then \(\log q=(\log\Delta-\log\log\Delta)/s+O_s(1)\), whereas \(\Delta/q^s\le(\log\Delta)/s-K_s\log\log\Delta+o(1)\). Taking \(K_s>C_s+1\) proves the stated bound. In a Steiner triple system every pair belongs to exactly one triple, so \(\Delta=(n-1)/2\). Thus \((1+o(1))\sqrt{n/\log n}\) tokens suffice. The strategy is existential. We make no efficiency claim.

\subsection{What changes when the offers are adaptive?}\label{what-changes-when-the-offers-are-adaptive}

A Berge cycle of length \(r\) consists of \(r\) distinct vertices in cyclic order and \(r\) distinct edges, one containing each consecutive pair. Berge girth is the length of a shortest such cycle, or infinity if there is none. An exact transversal meets every edge in exactly one vertex.

\begin{itemize}
\tightlist
\item
  \href{https://arxiv.org/pdf/2606.18048v5\#page=10}{Dhawan, Methuku and Vo, v5, 10 November 2026, Conjectures 1.4 and 1.9} record Molloy\textquotesingle s 2019 question for triples of girth at least four and conjecture the ordinary bound for all linear uniform hypergraphs of uniformity at least three. Their Theorem 1.5 gives the list bound at Berge girth at least five.
\item
  \href{https://arxiv.org/pdf/2607.05256v2\#page=13}{Yu and Zhang, v2, 8 November 2026, Theorem 1.1 and Conjecture 5.1} prove a single-turn color-degree criterion at Berge girth at least five. Our single-turn claim covers the case of their conjecture without two-element edges, even allowing Berge triangles. Their full question includes two-element edges.
\item
  \href{https://github.com/zxcipo753/online-linear-hypergraph-paintability/blob/1f64e940848b2d4748cbd1caeaa10f598ba275a6/paper.pdf}{Peng and Wu, 10 December 2026, Introduction and Theorems 2 to 4} give the leading upper coefficient in this game for linear systems with an exact transversal, and a further result under a partition condition. They ask for the logarithmic saving even in ordinary painting of linear hypergraphs. Their obstruction to a single hard-core draw with degree-based risks does not apply to the sequential choices below.
\end{itemize}

For adaptive offers (1) uses the whole host degree at each size, which can be larger than any individual color degree. The same vertex can see entirely different tuples in the next turn. We prove an upper bound. The worst-case lower constant remains undetermined here.

%% file: sections/proof.tex
\section{Sequential choices}\label{sec:1}

The painter will decide one vertex at a time within a turn. Each decision can make several bad events more likely. We use the clique update of \href{https://github.com/zxcipo753/online-linear-hypergraph-paintability/blob/1f64e940848b2d4748cbd1caeaa10f598ba275a6/paper.pdf}{Peng and Wu, Section 2} in the following form.

Keep nonnegative entries called risks on a fixed graph. If its maximum degree is \(M\), start all risks below \(1/(4(M+1))\). In each step a random experiment may change a clique of entries, each having conditional mean at most its present value. One can always choose a possible outcome, successively and without seeing future experiments, keeping all entries strictly below one. Deterministic decreases are allowed.

Here is a proof. For a set \(S\) of entries and risk vector \(p\) let

\[ Q_S=\sum_{I\subseteq S\text{ independent}}(-1)^{|I|}
                  \prod_{i\in I}p_i .\]

Maintain \(Q_S>0\) for every \(S\). Singletons then give \(p_i<1\). Separating the terms using \(i\) gives \(Q_S=Q_{S-i}-p_i Q_{S\setminus N[i]}\) for \(i\in S\), with \(N[i]\) the closed neighborhood. Initially every ratio \(Q_S/Q_{S-i}\) is at least \(1-\xi\) for \(\xi=1/(2(M+1))\). Indeed induct on \(|S|\) from \(Q_\varnothing=1\). Removing at most \(M\) neighbors from \(S-i\) increases the polynomial by a factor at most \((1-\xi)^{-M}\le2\), so the subtracted fraction is at most \(2p_i\le\xi\).

The polynomial on the full graph is affine in the clique entries together, as every independent set uses at most one. Its coefficients there are negative by the recursion. Thus some outcome of positive probability keeps this polynomial positive in our finite experiments. Every other polynomial stays positive too. Otherwise move along the segment to that outcome until the first zero. All polynomials are then nonnegative, and the recursion propagates the zero to every superset, contradicting positivity along the segment.

We will use one step per vertex of an offer. The chosen outcomes need not be independent.

Write

\[ L=\log q,\quad A=100(s+1),\quad a=L^{-A},\quad
 \theta=1/L,\quad b=q/L^3,\quad \eta=L^{-16}.\]

Each blank vertex has a counter \(k_i\), initially \((1-3\theta)q\). Write \(x_i=1/k_i\) there and zero at painted vertices. Our permanent risks will maintain at every \(v\)

\[ \sum_{e\ni v}\prod_{i\in e-v} x_i < U=L-(A+7)\log L.          \tag{2}\]

Here \(e-v\) means \(e\setminus\{v\}\). Initial slack is at least \(\log L\) by (1), since inflating the products costs \(O_s(1)\).

Suppose \(g_i\) tokens are offered at \(i\). Retain \(m_i=\min(g_i,\lceil k_i\rceil)\) of them arbitrarily, dropping tuples with any discarded choice. Unpainted counters after the turn become

\[ k'_i=\max\{b,k_i-(1-\theta)g_i\}.\]

We will force a paint if \(g_i\ge k_i\). In the single-turn variant omit (2) and all permanent risks. Use the same initial counters, so \(g_i=q\ge k_i\). For each token \(t\) its incident forbidden tuples still satisfy (2) at its vertex when summing over their edges only, by the token version of (1).

\subsection{The local experiment}\label{the-local-experiment}

Process the offered vertices once each in any fixed order. Give each retained token \(t\) at \(i\) an initial weight \(z_t=(1+\theta)x_i\) and a cumulative cost \(H_t=0\). For an unprocessed site put

\[ Z_i=\sum_{t\text{ at }i}z_t,\quad
 r_i=\min(1,m_i/k_i),\qquad
 P_i=\begin{cases}
 Z_i&r_i<1/4,\\
 r_i&r_i\ge1/4 .
 \end{cases}\]

Call the first case light and the second heavy. At its step paint \(i\) with probability \(P_i\), choosing proportionally to current weights if painting. Interpret zero total weight at a light vertex as no paint. We will keep \(Z_i<1/2\) at light vertices and \(Z_i>r_i\) at heavy ones until their steps. Thus each token has choice probability at most its weight.

At the step of \(w\) a token \(t\) at a future vertex \(i\) can be forbidden by the current decision if an edge containing \(w,i\) has all other sites processed with choices completing the tuple apart from \(w,i\). Call this a hit if the required token at \(w\) is taken. For fixed \(w,i\) at most \textbf{one} token at \(i\) is threatened, by at most one choice at \(w\). Indeed the edge is unique by linearity, and at least one other choice has already been made, specifying the tuple by the matching condition. If the hit has conditional probability \(p_t\) set

\[ H_t\gets H_t-\log(1-p_t),\qquad
 z_t\gets z_t\,\frac{\mathbf1_{\text{no hit}}}{1-p_t}.         \tag{3}\]

Use \(p_t=0\) for other tokens. No forbidden tuple can be completed since its last token would have been hit. On unprocessed sites the weights are martingales for these experiments. The first task is to keep

\[              H_t\le L-(A+4)\log L,\quad z_t\le a.            \tag{4}\]

The second inequality follows from the first by (3) and \(z_t(0)\le(1+\theta)/b\).

\section{Paying for simultaneous hits}\label{sec:2}

For example, suppose two triples share only \(w\) and their other processed vertices have made the required choices. One choice at \(w\) of probability \(p\) could now hit both remaining tokens. Each token separately keeps its mean in (3). Their product has mean multiplier \((1-p)/(1-p)^2=1/(1-p)\). Ignoring these simultaneous hits would lose the product estimate. For tokens \(t,u\) on distinct sites let \(D_{tu}\) sum the conditional probabilities of hitting both in the same step, while both sites are future. We will maintain \(D_{tu}<\eta\). It is identically zero for sites at distance greater than two in the graph joining sites on a common edge.

\subsection{Two families of products}\label{two-families-of-products}

Use the following lists from retained tuples of the current turn only. Each term specifies one token per site in a nonempty set and designates a last site. Include a term only if all its sites precede the targets and the designated site comes last among its sites.

\begin{itemize}
\tightlist
\item
  For \(t\) take the other tokens of each tuple containing \(t\), designating the last of these. Use this for the cost of \(t\).
\item
  For \(t,u\) take two tuples on distinct edges, one through each target, meeting at a site \(w\) \textbf{other} than their target sites. Require the same token at \(w\). Remove the two targets and take the union of what remains, designating \(w\). Use this for \(D_{tu}\). The two edges must be distinct for a joint hit since at the hit only one future site can remain on either witnessing edge.
\end{itemize}

The value of a term is the product of the current weights of its future tokens times indicators that its processed tokens were taken. Immediately before its last step freeze the product permanently at its current value, \textbf{including} the weight of its last token. Thus every term always has value at most \(a\) on a safe history. The sum \(Y\) of the terms controls every cost already incurred on its list. Indeed each possible hit or joint hit charges at most the frozen weight of the triggering token. In particular for a single target \(H_t\le(1+2a)Y\), using \(-\log(1-p)\le(1+2a)p\) for \(p\le a\). For two targets \(D_{tu}\le Y\).

Within a list every site lies in \(O_s(1)\) terms. At a single target the terms are site-disjoint by linearity and the tuple matching condition. For two targets a site on the first side determines that edge. It permits at most \(s\) choices of \(w\), each determining the second edge. The reverse bound is the same. In either list each term has at most \(2s\) sites.

Initially, for a single target, (2) gives

\[              Y(0)\le (1+\theta)^s U
                         \le L-(A+6)\log L.\]

For two targets, fix the first edge and \(w\). The second edge contributes at least one further factor at most \((1+\theta)/b\). Thus \(Y(0)=O_s(L/b)\). This is where edge size at least three matters. Two ordinary graph edges can produce a joint hit without this extra factor.

\subsection{A product with credit for its remaining dependencies}\label{a-product-with-credit-for-its-remaining-dependencies}

Take an ordered collection of \(h=\lceil L^5\rceil\) terms on one list with mutually disjoint sites. Multiply their values. Let \(F\) be the set of still unprocessed tokens in the unfrozen terms. Multiply once more by

\[        \exp\left(2\sum_{\{i,j\}\subseteq F}(\eta-D_{ij})
                           +8sh a\, |F|\right).              \tag{5}\]

Here the indices in \(F\) denote tokens. Even if a bound first fails at the end of a step these expressions are defined using the actual updated costs. The corrected product has nonincreasing conditional mean, for the following reasons.

Freezing just drops nonnegative credit. When the processed site is absent from \(F\), the change in the uncorrected product has conditional mean multiplier

\[ \frac{\Pr(\text{no hit in }F)}{\prod_{i\in F}(1-p_i)}
 \le 1+2\sum_{\{i,j\}\subseteq F}\Delta D_{ij}.\]

This follows by the first two inclusion-exclusion terms for hits, \(\prod(1-p_i)\ge1-\sum p_i\ge1/2\) and \(|F|\le2sh\). The increments of \(D\) are predictable, so (5) pays. When processing a site represented in \(F\), at most one token there is required. Its probability is at most its weight. Even conditional on this choice, the remaining multipliers from (3) are at most \((1-a)^{-2sh}\) in product. Removing the processed token from \(F\) pays this cost by the last term of (5), and the other credits cannot increase. Zero terms remain zero.

For one list let \(B=L-(A+5)\log L\) on a single target and \(B=\eta\) on a pair. Use as risk the sum of corrected products over these collections, times \(2/B^h\). Initially this is at most

\[ 2\exp(O_s(h^2(\eta+a)))\big(Y(0)/B\big)^h < e^{-L^2}.\]

At the first possible failure, each new term is at most \(2a\), since (3) inflates an individual weight by at most \((1-a)^{-1}\). Each correction factor is at least \(\exp(-O_s(h^2 a))\), since any single increment in \(D\) is at most \(a\). If \(Y\ge B\), summing even over disjoint collections gives at least \((Y-O_s(ha))^h\) before correction. At each successive choice only \(O_s(h)\) terms can be excluded by the earlier sites. Hence the risk is greater than one as \(h^2 a=o(\eta)\). Keeping all risks below one therefore gives \(Y<B\) and implies (4) and \(D_{tu}<\eta\). In particular this reasoning needs no preliminary claim of independence between different hits.

\section{Keeping the token totals usable}\label{sec:3}

At a site \(i\) awaiting its step put

\[ B_i=\sum_{t\text{ at }i} z_t(2L-H_t),\qquad
 \tau=\sqrt a,\quad \kappa=L^4 .\]

At a preceding step, let \(J_i=z_t p_t\) for the one threatened token \(t\) there, zero if none. All conditional calculations refer to that step and the history so far. Equation (3) gives

\[ \begin{aligned}
 &\mathbb E\Delta Z_i=0,\quad \mathbb E\Delta B_i\le-J_i,\\
 &|\Delta Z_i|\le 2a,\qquad
       \mathbb E|\Delta Z_i|\le 2J_i,\\
 &|\Delta B_i|=O(La),\quad \mathbb E|\Delta B_i|=O(LJ_i).
 \end{aligned}                                                \tag{6}\]

Indeed the change of \(B_i\) uses \((2L-H_t)\Delta z_t\) and subtracts the \textbf{new} weight times \(-\log(1-p_t)\). The latter has expectation at least \(J_i\). All \(B_i\) stay nonnegative even one step past the bounds of (4).

While awaiting its step keep the following risks, using the appropriate one at each site:

\[ \exp\{\kappa(Z_i-1/2+\tau B_i)\}\quad\text{if light},
 \qquad
 \exp\{\kappa(r_i-Z_i+\tau B_i)\}\quad\text{if heavy}.\]

Initially \(B_i=O(L)\) and there is slack at least \(\theta/4\) before the correction in both cases. Each risk starts below \(e^{-L^2}\). By (6) the change inside parentheses has conditional mean at most \(-\tau J_i\), absolute value \(O(a)\) and second moment \(O(aJ_i)\). Hence each risk is nonincreasing in conditional mean, using \(e^u\le1+u+u^2\) for \(|u|\le1\) and \(\kappa a=o(\tau)\). Discard the entry at the step of \(i\). This proves the required bounds on \(Z_i\). In particular the experiment is legal at every safe position.

The single-turn proof now needs only the locality check below. For adaptive turns we must also preserve (2).

\section{Passing the estimates between turns}\label{sec:4}

At a turn boundary the permanent risk at \(v\) is

\[ \exp\left\{\kappa\left(
 L^{-1}\sum_{e\ni v}\prod_{i\in e-v}x_i-U/L\right)\right\}.\]

It starts below \(e^{-L^2}\). During a turn use the following interpolation, keeping \(v\) fixed. Set

\[ c_e=L^{-1}\prod_{i\in e-v}x_i,\quad
 c_i=\sum_{e\ni v,i}c_e\quad(i\ne v),\]

using pre-turn values. Then \(\sum c_e\le1\), \(\sum c_i\le s\) and \(c_i\le b^{-2}/L\) by linearity and edge size. The last bound controls the effect of revealing the paint at a whole site.

At an offered vertex define \(\rho_i=k_i/k'_i\) when \(g_i<k_i\), and zero otherwise since then a paint is certain. Thus \(0\le\rho_i\le L\). Let \(P_i\) be as before while pending and the actual paint indicator after its step. Put \(f_i=\rho_i(1-P_i)\). At other sites take \(f_i=1\). Use

\[ \begin{aligned}
 R &=\sum_{e\ni v}c_e\prod_{i\in e-v} f_i,\\
 \Phi &= R+\tau\sum_{i\ne v\text{ pending}} c_i
                  (P_i+\mathbf1_{\text{light }i} B_i)
 \end{aligned}                                                \tag{7}\]

and risk \(\exp(\kappa(\Phi-U/L))\). At the end it agrees with the permanent risk, because \(f_i\) multiplies the old \(x_i\) to give the new one. At the start \(f_i\le1-\theta r_i\) at offered sites. Indeed \(P_i\ge r_i\) there initially and, for \(g_i<k_i\), \(\rho_i\le 1/(1-(1-\theta)r_i)\). Thus \(R\) saves at least \((\theta/s)\sum c_i r_i\) compared with its pre-turn value, setting \(r_i=0\) off the offer. This pays for the extra sum since initially \(P_i+B_i=O(Lr_i)\).

\subsection{The drift of a product of blank probabilities}\label{the-drift-of-a-product-of-blank-probabilities}

Process \(w\), taking \(c_w=0\) when \(w=v\). Define

\[            J=c_w P_w+\sum_{i\ne v\text{ future light}} c_i J_i\]

using values just before the step. Each \(\Delta P_i\) has conditional mean zero. At \(w\) its absolute value is bounded by one with expected absolute value at most \(2P_w\). At future light sites (6) applies. There is no other change to \(P\).

In the expansion of \(\Delta R\), the linear terms therefore have zero mean. Each higher term has at least one factor \(\Delta P_i\) at a future light site, of magnitude at most \(2a\). Bound that factor by \(2a\), use expected absolute value on another changed factor, and bound the remaining factors apart from \(\rho\) by one. This gives

\[ \mathbb E\Delta R\le O_s(L^s a J).\]

Telescoping each product and using \(\rho_i\le L\) gives

\[ |\Delta R|\le O_s(L^s)(b^{-2}+a),\qquad
 \mathbb E|\Delta R|\le O_s(L^s J).\]

The extra sum in (7), including its factor \(\tau\), has mean change at most \(-\tau J\) by (6) and removal of the pending term at \(w\). Its absolute change is at most \(O_s(\tau L)(b^{-2}+a)\) since \(B_w\le2LZ_w\) at a light site. Its squared change has expectation

\[ O_s(\tau^2 L^2)\left(b^{-2}+a\right)J .\]

Indeed for the pending term removed at \(w\) use \(B_w\le2L P_w\) if light and \(c_w\le b^{-2}\). For the other terms use (6), multiplying the absolute bound for their total change by the bound for its expected absolute value.

Consequently

\[ \mathbb E\Delta\Phi\le-\tfrac12\tau J,\qquad
 \kappa|\Delta\Phi|=o(1),\qquad
 \kappa\mathbb E(\Delta\Phi)^2=o(\tau)J.\]

The last estimate uses \(\kappa L^{2s}(b^{-2}+a)=o(\tau)\). The same exponential inequality as before proves the conditional mean requirement. This step permits a single decision to affect many future sites in a row.

\subsection{Exhaustion and locality}\label{exhaustion-and-locality}

When \(k_i=b\) we no longer decrease it. Start one more permanent risk per site at \(e^{-L^2}\). Whenever this site receives an offer starting at the floor, multiply the old risk by

\[                       e^{r_i/2}(1-P_i).\]

Initially in that turn this is a multiplier at most one. Subsequently it is a nonnegative martingale factor until the paint decision, by (3) or the constant heavy probability. A paint makes the entry zero permanently. Thus while blank the site spends fewer than \(2bL^2\) tokens on turns starting at the floor, since every such turn with \(g_i\ge b\) forces a paint. Before reaching the floor, including a possible overshoot, a still blank site spends at most

\[ \frac{(1-3\theta)q-b}{1-\theta}+\frac b{1-\theta}.\]

Indeed a turn crossing the floor while staying blank starts at \(k_i\) and spends less than \(k_i\). Earlier turns spend \(((1-3\theta)q-k_i)/(1-\theta)\). Thus the total spent while blank is strictly less than \(q\) for large \(q\), since \(2bL^2=2q/L\). This accounts for all offers, including discarded tokens. Play is finite since each turn spends at least one token.

\begin{namedproof}{Theorem}{paint}{Completion of the proof}

It remains to justify the fixed graph for the adaptive local lemma. The graph on sites joining two on an edge has maximum degree polynomial in \(q\) for fixed \(s\), by (1). In the single turn discard edges with no tuples first, then sum the token bounds over at most \(q\) tokens per site. Center permanent risks at their sites. For each site reserve in advance \(q\) sets of temporary entries for successive turns offering there. Each set has a mass entry, one entry per possible token position for the single-target risks and one per possible token pair for the two-target risks centered at that site. The other site need only be within distance two. Start all reserved entries at \(e^{-L^2}\) and decrease to the indicated values when used. Drop these entries to zero after use.

Join any entries centered within distance ten. All entries that may change at the step of \(w\) are centered within distance five of \(w\). Indeed hits and joint costs change at neighbors, the products use sites within distance two of the first target, and (7) uses neighbors of the center. This refers to \textbf{changes in the current entries}, even if the past decisions determining their values have global dependencies. All deterministic decreases can be performed singly. The maximum risk degree is polynomial in \(q\) for fixed \(s\), so \(e^{-L^2}\) suffices at initialization. Applying the rule at every step proves the claims.\end{namedproof}

\section{Random sublists for a fixed correspondence cover}\label{sec:5}

Consider an \(n\)-vertex linear \((s+1)\)-uniform hypergraph, fixed \(s\ge2\), with a list of \(Q\) tokens per vertex. Fix the forbidden matchings before sampling. Let \(\Delta\) bound the number of forbidden tuples through any one token. Sample \(m\) tokens independently at each site, uniformly without replacement there. No later adaptive choice of the matchings is allowed.

\begin{statementblock}{Corollary}{sample}{Random sublists}

For every fixed \(0<\epsilon<1\), if \(m\) is sufficiently large, \(m\le Q\) and

\[                 \Delta/Q^s\le (1-\epsilon)\log m,             \tag{8}\]

then failure to admit a coloring has probability at most

\[                 n\exp(-c_{s,\epsilon}m^{s+1}\log m).          \tag{9}\]

For \(s=1\) the same holds for simple graphs with no four-cycle, even if they contain triangles.

\end{statementblock}

\textbf{Proof.} Fix one vertex and condition on its sample. Write \(X_t\) for the number of surviving tuples through a sampled token \(t\). Each indicator in this count has mean \((m/Q)^s\). Any product of distinct indicators, even across the sampled tokens here, has expectation at most the product of these means. Indeed different incident edges use disjoint other sites. Different requirements on one edge request different tokens at each site, and the probability of meeting \(j\) of them there is \((m)_j/(Q)_j\le(m/Q)^j\) using falling factorials.

For any \(h\) sampled tokens at this vertex, expansion of the exponential moment of their summed counts therefore gives the usual independent Bernoulli upper bound. More explicitly at parameter \(u>0\) each factor expands as \(1+(e^u-1)I\) and the moment is at most \(\exp((e^u-1)h(1-\epsilon)m^s\log m)\) by (8). The chance that each count exceeds \((1-\epsilon/2)m^s\log m\) is at most \(\exp(-\Omega_\epsilon(h m^s\log m))\), taking \(u\) sufficiently small.

Choose a fixed small \(\delta>0\) with \((1-\delta)^s>1-\epsilon/2\). Set \(h=\lfloor\delta m\rfloor\). Sum over at most \(2^m\) choices and all vertices. Outside the exception in (9), trim each sample to \(m-h\) tokens of low count. Since

\[ (1-\epsilon/2)m^s\log m
 \le (m-h)^s(\log(m-h)-C_s\log\log(m-h))\]

eventually, the color-degree bound applies. In the graph case use \(C_2\) in this calculation and the extension (13) below with rank parameter two and \(C=1\). Two different vertices have at most one common neighbor, so the left side of (13) is at most \(1/(m-h)\le(\log(m-h))^{-26}\) for large \(m\). Trimming cannot create tuples. This proves (9).

For fixed \(0<\beta<1\) take

\[ Q\ge(1+\xi)(s\Delta/(\beta\log\Delta))^{1/s},\qquad
 m\ge\max\left\{\Delta^{\beta/s},
 C\left(\frac{\log n}{\log\log(3n)}\right)^{1/(s+1)}\right\}\]

with \(\xi>0\), \(n\ge2\) and \(m\le Q\). Then (8) holds for some \(\epsilon\) depending only on \(s,\xi\). Thus for sufficiently large \(\Delta\) and \(C=C(s,\xi)\) the failure probability is at most \(1/n\). This implies \href{https://arxiv.org/pdf/2607.05256v2\#page=13}{Yu and Zhang, Conjecture 5.2} including the graph case. For \(s\ge2\) it answers \href{https://arxiv.org/pdf/2606.18048v5\#page=10}{Dhawan, Methuku and Vo, Question 1.11} by taking \(Q\) at the lower bound rounded up. In their range \(\log n\le\Delta\) even their stated sample size fits this \(Q\) eventually. The argument adapts the trimming in their \href{https://arxiv.org/pdf/2606.18048v5\#page=51}{Theorem 7.1} to matchings and keeps the logarithm in the deviation exponent.

\subsection{An obstruction at the same order of the exponent}\label{an-obstruction-at-the-same-order-of-the-exponent}

For fixed \(s\ge2\) the exponent in (9) has the right order for some covers satisfying (8). Take \(d=\lceil 2(s+1)m^s\log m\rceil\) and a prime \(p\) between \(d\) and \(2d\). Use \(s+1\) parts indexed by \(j=0,\ldots,s\), each a copy of the field on \(p\) elements. Use lines \((j,b+cj)\) over all \(b\) and \(d\) distinct slopes \(c\). The hypergraph is linear of degree \(d\) on \(N=(s+1)p\) sites.

Give each site the same \(Q=\lceil C'm\rceil\) choices with \(C'\) large enough for (8) at \(\Delta=d\). On each edge take an independent uniform perfect forbidden matching on the first \(m\) choices only, using independent permutations at the other \(s\) coordinates. The expected number of colorings from these first choices is

\[ m^N(1-m^{-s})^{Nd/(s+1)}<1.\]

Fix a realization with no such coloring. The samples on this component all equal these first choices with probability \(\binom Qm^{-N}=\exp(-O_{s,\epsilon}(m^{s+1}\log m))\). Taking independent samples on disjoint copies makes failure likely once the logarithm of their number exceeds a sufficiently large constant times \(m^{s+1}\log m\). This example uses correspondence constraints and \(Q\) of order \(m\). It gives no necessity statement for ordinary lists or the restricted range \(\log n\le\Delta\).

\section{Fractional coloring with no forward degree bound}\label{sec:6}

A hypergraph is \(d\)-degenerate if its vertices can be ordered so that each vertex comes last in at most \(d\) edges. The number of edges in which a vertex comes earlier can be arbitrarily large. We can discard this forward degree if we seek a distribution on independent sets, meaning sets containing no edge.

\begin{statementblock}{Theorem}{fractional}{Simultaneous inclusion probabilities}

Let \(s\ge2\) be fixed and order the vertices of a finite linear \((s+1)\)-uniform hypergraph. Give them nonincreasing numbers \(d_v\) above a sufficiently large constant depending only on \(s\). Assume that at most \(d_v\) edges have \(v\) as their last vertex. There exists a random independent set \(I\) satisfying simultaneously

\[ \Pr(v\in I)\ge
 \left(1-O_s\left(\frac{\log\log d_v}{\log d_v}\right)\right)
              \left(\frac{\log d_v}{s d_v}\right)^{1/s}.        \tag{10}\]

\end{statementblock}

Taking \(d_v=d\) gives fractional chromatic number at most \((1+o(1))(sd/\log d)^{1/s}\) for all \(d\)-degenerate linear hypergraphs of this uniformity. A fractional coloring assigns nonnegative weights to independent sets so that those containing any given vertex have total weight at least one. The fractional chromatic number is the minimum total weight. Use a degeneracy order and divide the probabilities of independent sets by the uniform lower marginal bound to obtain the stated weights. Taking \(d_v=\deg(v)\) in decreasing order gives local demands, including an independence bound by summing (10). One can also floor the degrees at a large constant.

These are the upper bounds in \href{https://arxiv.org/pdf/2610.08707v2\#page=24}{Dhawan, Li, Methuku, Vo and Yuan, v2, 16 October 2026, Problems 5.2 and 5.3}. Their Theorem 1.5 supplies the matching degeneracy lower bound even at large fixed girth. Our rule below is a stopped version of \href{https://arxiv.org/pdf/2610.06499v1\#page=6}{Yu and Zhang, 5 October 2026, Algorithm 1}. Their Corollaries 1.4 and 1.6 give corresponding sharp asymptotics excluding Berge four-cycles. Their local result also treats arbitrary vertex prices, which (10) does not.

\subsection{A local stop in an actual random process}\label{a-local-stop-in-an-actual-random-process}

Write

\[ L_v=(\log d_v)/s,\quad a_v=L_v^{-A},\quad
 \eta_v=L_v^{-16},\quad
 x_v=\left(\frac{L_v-(A+10)\log L_v}{d_v}\right)^{1/s}.\]

Here \(A=100(s+1)\) as before. Let \(R_v\) consist of all the other vertices of the edges ending at \(v\). They precede \(v\), so \(x_i\le x_v\), \(a_i\le a_v\) and \(\eta_i\le\eta_v\) on \(R_v\).

Use (3) with one token per vertex, forbidding each edge. Start with \(z_v=x_v\) and \(H_v=0\). Take each vertex when processed with its actual conditional probability \(z_v\). There is no selection by the local lemma. After each step suppress any still pending vertex \(v\) if either

\[ H_v>L_v-(A+4)\log L_v
 \quad\text{or}\quad
 D_{ij}\ge\eta_v\ \text{ for some distinct }i,j\in R_v.       \tag{11}\]

Suppression sets \(z_v=0\) permanently. Update costs only for active pending vertices, counting joint hits only while both are active and pending. A vertex that was hit can also be declared inactive. Costs already accumulated remain on record.

These rules give \(z_v\le a_v\) at the start of every step since before suppression or a hit \(z_v=x_v\exp(H_v)\). Also, before suppression a single update at \(v\) leaves its weight at most \(2a_v\), since the current vertex is earlier. Every edge is avoided. Without the resets the one-step updates preserve the mean of a pending weight. Thus it suffices to show that (11) causes a reset at \(v\) with probability at most \(e^{-L_v^2/2}\), because \(2a_v e^{-L_v^2/2}=o(x_v/L_v)\).

First bound the chance of the individual cost test while \(v\) is active, stopping on the step when \(v\) first becomes inactive or just before its own choice. Apply the single-target proof of (5) to edges ending at \(v\) with parameters \(L_v,a_v,\eta_v\) and \(h=\lceil L_v^5\rceil\). All pending factors lie in \(R_v\). Thus (11) ensures every required pair cost is below \(\eta_v\) until the stopping step, even if other vertices have been suppressed. Setting a weight to zero can only decrease a pending product. On the stopping step a pair cost can exceed the bound by at most \(a_v\). The initial sum is at most \(d_v x_v^s=L_v-(A+10)\log L_v\). Consequently the normalized sum of corrected products stopped there has expectation at most \(e^{-L_v^2}\), and value above one if the individual test fires, exactly as in (5).

\subsection{Only one side needs to be reliable}\label{only-one-side-needs-to-be-reliable}

For any \(i<j\) in the order we claim

\[                 \Pr(D_{ij}\ge\eta_i)\le e^{-L_i^2}.           \tag{12}\]

It would be circular to assume the costs of all pairs across \(R_i\) and \(R_j\) are small. Take the two-target list used in (5), with the common triggering vertex \(w\) before both targets. The first edge ends at \(i\), the second at \(j\). Keep the usual product on the \(s\) vertices of the first edge other than \(i\). On the second side apart from \(w,j\) there is at least one vertex \(y\) and it precedes \(w\). Pick one such \(y\) in advance. Ignore the rest of that side and multiply the first product by

\[ \begin{cases}
 a_i &\text{before processing } y,\\
 \mathbf1_{\{y\text{ taken}\}}&\text{afterwards}.
 \end{cases}\]

Freeze as usual just before \(w\). This product still pays the joint charge since a joint threat requires \(y\) to have been taken. Initially the sum is at most \(s a_i d_i x_i^s\le s a_i L_i\), as fixing the first edge and \(w\) determines the second edge.

Stop on the first step making either target inactive, or before processing \(i\). No joint charge accrues thereafter. Take \(h=\lceil L_i^5\rceil\) terms disjoint on their full site sets, including the ignored sites. In (5) use the parameters at \(i\). Include only pending ordinary factors on the first side in the pair sum, and include also the pending designated \(y\) sites in the count in the last exponent. The former are all in \(R_i\), so their costs are controlled until the stopping step.

To check this modified correction, when processing a designated \(y\), its selection probability is at most \(a_y\le a_i\). Even conditional on its selection the inflation of all other factors is at most \((1-a_i)^{-2sh}\), paid for by the drop in the count in (5). At any other step the old calculation applies. In particular the treatment of external steps never requires a joint bound involving \(y\). The disjointness and bounded multiplicity estimates remain valid and each term retains a factor at most \(2a_i\) until frozen. The same normalized sum with \(B=\eta_i\) thus has initial value below \(e^{-L_i^2}\) and stopped value greater than one on the event in (12), proving that bound.

For (11) there are at most \((s d_v)^2\) pairs. For each, \(\eta_i\le\eta_v\) and \(L_i\ge L_v\) at its earlier end. Summing (12) and the individual bound proves the claimed reset probability and hence (10). The dependence on earlier vertices only is essential to this summation. A vertex can occur in arbitrarily many \textbf{later} tests.

\section{Pair degrees, repeated contexts and two-element edges}\label{sec:7}

Two kinds of overlap affect the proof differently. A pair of vertices may lie together in many edges. Or replacing one vertex by the other may often produce another edge. In the second case the two-target estimate can lose its extra small factor.

\begin{statementblock}{Theorem}{overlap}{A criterion allowing two-element edges}

Fix \(s\ge2\). Allow simple hypergraphs of edge sizes \(2\) through \(s+1\). Suppose each pair of vertices occurs in at most \(C\) edges, \(C\ge1\). Use (1) with the extra subtraction \(10\log C\) on the right, either for the host under adaptive offers or per token in the single-turn case. For distinct vertices \(i,j\) let \(\mathcal S_{ij}\) consist of the sets \(S\) disjoint from \(i,j\) such that both \(S+i\) and \(S+j\) are edges. Require

\[       \sum_{S\in\mathcal S_{ij}}q^{-|S|}
                     \le L^{-3s-20},\quad L=\log q.            \tag{13}\]

Then the corresponding painting or coloring conclusion still holds.

\prooflink{overlap}{Proof}\end{statementblock}

For linear hosts these common sets can only be singletons and count common neighbors via two-element edges. Thus (13) covers the full range of edge sizes in Yu and Zhang\textquotesingle s Conjecture 5.1 when those common neighborhoods are small. Four-cycles with arbitrarily large such multiplicities remain outside this argument. For fixed uniformity at least three, any fixed positive slack in the leading constant permits \(C\) up to a sufficiently small positive power of \(q\) when (13) holds.

\begin{namedproof}{Theorem}{overlap}{Proof}

\textbf{Changes to the estimates.} Write \(a_0=L^{-A}\) for the old cap. Keep \(L,\eta,A,h,\theta,b,\kappa\) as in the proof. Subtract \(10\log C\) also from \(U\) in (2). In (4) and the single-target threshold \(B\) subtract \(5\log C\) from the cost thresholds, so the new weight cap is \(a=a_0/C^5\). These thresholds are positive since \(\log C\le L/10\). The initial and final slacks used at the thresholds still hold.

At the step of \(w\) all hits at one site are computed from the same actual choice. Use the conditional probability of \textbf{any} witness for the token in (3). Per target token there are at most \(C\) witnessing tuples, each requiring one choice at \(w\), so \(p_t\le C a\). Per fixed actual choice at \(w\) there are at most \(C\) tokens hit at a given future site, by the matching condition. The second fact holds for two-element edges too, where many different choices could have threatened different tokens before the decision. Thus joint probabilities are at most \(C a\), and both the correction and the cost estimates work with \(C a\) in place of \(a\).

For a pair of targets, take the union of the two other-token sets only if they agree on all common sites. Neither witnessing edge can contain the opposite target site, as it is still future. Include every possible common trigger \(w\) subject to the same rule that all other sites in the union precede it. The resulting product counts each common site only once. All joint charges are paid even when there are several witnesses, by the union bound.

If the other-site sets differ, charge to the smaller set, breaking ties by the target order. For its tuple there are at most \(s C\) second tuples after choosing the trigger and the other edge. The union contains an extra factor at most \((1+\theta)/b\). If the other-site sets agree there is just one pair of tuples per set for these targets, and the last site is fixed. Hence the initial sum for the pair is at most

\[          O_s(LC/b)+(2L^3)^s L^{-3s-20}=o(\eta).\]

Each site occurs in \(O_s(C^2)\) terms of a list by fixing the side on which it occurs, then the first edge, the trigger and the second edge. Consequently the exclusion at each disjoint choice is \(O_s(h C^2 a)\) in value, still sufficient because \(h^2 C^2 a=o(\eta)\). The weight increase per pending token and the correction for a processed site use \(1/(1-C a)\) in place of \(1/(1-a)\).

In (6) sum \(J_i=\sum_t z_t p_t\) over all threatened tokens there. The same expectation bounds follow by addition. For absolute bounds \(\sum_t p_t\le C\) by the bound on actual hits. The total increase from surviving tokens is at most \(2 C a\), and the total removed at most \(C a\). This gives (6) with absolute bounds \(O(C a)\) and \(O(L C a)\). Use \(\tau=\sqrt{a_0}\) in all risk estimates. In (7) we now have \(c_i\le C/(b L)\), still smaller than \(a_0\), and \(C a\le a_0\) in the other bounds. Thus the drift and variance calculation, reserve and locality apply without further loss.\end{namedproof}